\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\M}{\mathcal M}
\newcommand{\HH}{\mathcal H}
\newcommand{\A}{\mathcal A}
\newcommand{\R}{\mathcal R}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\DR}{\mathrm{dR}}

\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\cC}{\mathcal C}
\newcommand{\HHW}{\mathsf A}

\title{The generic Newton polygon and \texorpdfstring{$a$}{a}-number on the\\
\texorpdfstring{$p$}{p}-rank strata of curves and Prym varieties}
\author{Christopher D. Long}
\date{31 December 2026}
\hypersetup{pdftitle={The generic Newton polygon and a-number on the p-rank strata of curves and Prym varieties},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Let $g\ge2$ and $n=g-f>0$. On every irreducible component of the locus of smooth curves of genus $g$ and $p$-rank $f$ we prove that the generic $a$-number is one. For $n\ge2$ the slopes strictly between zero and one are $1/n$ and $1-1/n$, each listed $n$ times. This proves a conjecture of Pries and answers her question about the first slope. In odd characteristic the same results hold for hyperelliptic curves and for Pryms of connected double covers with variable base and a prescribed number of branch points, using the Prym dimension in place of the genus. On each Prym rank stratum the generic base is ordinary, and conversely. The conormal space of the reduced stratum consists of multiples of a single differential. A deformation at its zeros determines the Cartier kernel. A divided iterate of crystalline Frobenius then detects the first positive slope.
\end{abstract}

\section{Results}\label{sec:results}

Work over an algebraically closed field $k$ of characteristic $p>0$. Curves are smooth, projective and geometrically connected unless otherwise specified. The $p$-rank of an abelian variety $A$ is the integer $f$ such that $\#A[p](k)=p^f$. Its $a$-number is $\dim_k\Hom(\alpha_p,A)$. For a curve use its Jacobian. Slopes are those of Frobenius on first crystalline cohomology at a geometric point, with the valuation of $p$ equal to one. All generic assertions refer to geometric generic points, and all individual strata are given their reduced structures.

Write $\nu_{d,f}$ for the following list of slopes in dimension $d$, putting $n=d-f$. It contains $f$ zeros, $f$ ones and the additional entries
\begin{equation}\label{eq:polygon}
\begin{cases}
\text{none} & n=0,\\
1/2,\ 1/2 & n=1,\\
(1/n)^{\times n},\quad (1-1/n)^{\times n} & n\ge2 .
\end{cases}
\end{equation}
Here exponents indicate multiplicities. This is the lowest symmetric Newton polygon with $p$-rank $f$. Indeed a slope in lowest terms occurs with multiplicity divisible by its denominator. A positive slope below $1/2$ must fit together with its complement in the remaining $2n$ dimensions. The same argument, or convexity on either half, gives the assertion about polygons.

\begin{theorem}\label{thm:curves}
Let $g\ge2$ and $0\le f<g$. On every irreducible component of the $p$-rank $f$ stratum of $\M_g$ the generic curve has $a$-number one and Newton polygon $\nu_{g,f}$. For $p>2$ the conclusion holds also on every component of the corresponding stratum of the hyperelliptic locus $\HH_g$.
\end{theorem}

The strata are nonempty by \cite[Theorem 4.1 and the paragraph following it]{ap} and \cite[Theorem 2.3]{gp}. For $f=0$ and $g\ge4$ the two assertions on $\M_g$ answer Questions 9.9 and 6.30 of Pries \cite{priesnotes}, respectively. The assertion on the $a$-number gives both parts of \cite[Conjecture 3.6]{pries}. In its group scheme notation the generic $p$-torsion is $(\Z/p\oplus\mu_p)^f\oplus I_{g-f}$ by \cite[Proposition 3.2]{guide}. Each component of the closed locus of $p$-rank at most $f$ has generic $p$-rank $f$, as also follows below.

Throughout the double-cover statements assume $p>2$. Let $\R_{h,2r}$ be the moduli stack of connected smooth double covers $\pi:C\to B$ of smooth curves of genus $h$ with $2r$ distinct branch points, allowing $r=0$. Require $2h-2+2r>0$ and $g(C)=2h-1+r\ge2$. Write
\[
 A=\ker(\Jac C\longrightarrow\Jac B)^0,\qquad d=\dim A=h-1+r,
\]
using the norm map. The base and the branch divisor vary. The stratum refers to the $p$-rank of $A$ alone.

\begin{theorem}\label{thm:prym}
For $0\le f\le d$ the stratum of $\R_{h,2r}$ of Prym $p$-rank $f$ is nonempty and pure of codimension $d-f$. On every component the generic Newton polygon of the Prym is $\nu_{d,f}$, and its generic $a$-number is one if $f<d$.
\end{theorem}

For $h=0$ the Prym is the whole Jacobian. Forgetting the cover gives the hyperelliptic locus, since the hyperelliptic involution is unique. For the componentwise assertion it already suffices that every geometric generic curve of this locus has its double cover, unique up to target isomorphism. The conclusions do not settle irreducibility.

\begin{theorem}\label{thm:other}
In $\R_{h,2r}$, on every component on which we prescribe the $p$-rank of the Prym, the generic base is ordinary. Conversely, on every component on which we prescribe the $p$-rank of the base, the generic Prym is ordinary.
\end{theorem}

For instance, for every odd prime and every $h\ge2$ there is an \'etale double cover of an ordinary genus-$h$ curve with Prym of any prescribed $p$-rank from $0$ to $h-1$. One may require the Prym to have the polygon \eqref{eq:polygon}. This gives the ordinary-base case of \cite[Question 1.1]{celik}. Indeed one can work over $\overline{\F}_p$ and take a closed point of the nonempty open of base ordinarity and generic Prym polygon, using semicontinuity of the polygon \cite[Corollary 2.3.2]{katz}. The question with both factors nonordinary is separate.

Section~\ref{sec:additional} gives two applications. We prove ordinarity for the Pryms of all connected \'etale double covers of a generic hyperelliptic curve of given $p$-rank. We also realize the polygons obtained from \eqref{eq:polygon} with $n\ge3$ by adjoining one or two supersingular elliptic factors, and prove purity in the first case.

\subsection{Earlier work}

Faber and van der Geer \cite[Theorem 2.3]{fvdg} proved the codimension formula for curves. Their subsequent remark asks about transversality. Proposition~\ref{prop:trans} gives it at $a$-number one, hence generically on each nonordinary stratum of smooth curves. Glass and Pries \cite[Proposition 2.2 and Theorem 2.3]{gp} proved the hyperelliptic dimension and existence results in odd characteristic.

Pries \cite[Proposition 3.7 and Theorems 4.1--4.3]{pries} gave an induction on $g$ for fixed $g-f$ and proved the $a$-number assertion for $g-f=2,3$ on $\M_g$ and for $g-f=2$ on $\HH_g$. For $g-f=3$ on $\HH_g$ in characteristics three and five see Elkin and Pries \cite[Theorem 4.2]{elkin}. For $g-f=4$ on $\M_g$ in characteristics two and three see Dragutinovi\'c \cite[Corollary 6.7]{drag}.

Achter and Pries \cite[Proposition 5.4, Corollaries 5.5 and 5.6 and Section 6]{ap} obtained reductions and results for the Newton polygon, including every component for $g-f=3$ and existence of a component for $g-f=4$ on $\M_g$. Their earlier hyperelliptic result \cite[Corollary 3.16]{aph} excludes generic supersingularity at $p$-rank zero for $g\ge3$ in odd characteristic. For examples attaining the minimum at rank zero in genera five and six under congruence conditions see Li, Mantovan, Pries and Tang \cite[Theorem 5.4]{lm3}, \cite[Theorem 7.4]{lmspecial}. In the ambient deformation problem Oort \cite[Proposition 2.7 and Theorem 3.4]{oort} computes polygons from a normal form and describes Newton strata in the principally quasi-polarized deformation space at $a$-number at most one. Here we must detect the polygon along the curve or cover locus itself.

For prescribed base rank the \'etale case of Theorem~\ref{thm:other} follows from Ozman and Pries \cite[Theorem 4.5 and Proposition 6.1]{op}. Yang \cite[Corollary 3.6]{yang} treats prime cyclic covers, including ramification, with a Frobenius stability condition, excluding base genus two of rank zero. For degree two the condition is automatic since $p$ has order one modulo two \cite[Definition 3.3 and Lemma 3.2(i)]{yang}. Section~\ref{sec:other} gives a uniform proof and treats the reverse question with prescribed Prym rank.

For almost ordinary Pryms and simultaneous low ranks see \cite[Theorem 1.2]{op} and \cite[Theorem 7.6 and Corollary 7.7]{celik}. Chang, Dragutinovi\'c, Groen, Lin, Pacheco-Tallaj and Singhal \cite[Theorem 3.12 and Corollaries 3.14 and 3.16]{ell} treat total rank for double covers of a fixed elliptic curve and for bielliptic curves. In particular over a fixed ordinary elliptic curve they realize all Prym ranks. Theorem~\ref{thm:prym} imposes a single Prym rank condition in the full double-cover space. Its proof uses deformations of the base for $h>0$.

\subsection{Method}

We first compute the conormal space at a generic point without assuming any rank for the first Hasse--Witt matrix beyond its stable rank. Over the geometric generic residue field $\Omega$, a horizontal image of an iterate of Frobenius gives a line $\Omega v$ in the space of regular differentials, and the conormal space is $vW$ for a space $W$ of dimension $n$. We prove that
\[
 w\in W,\quad w^2\in vW \quad\Longrightarrow\quad w\in\Omega v .
\]
In odd characteristic the key is that $v$ has only simple zeros, including over an imperfect function field after geometric base change. In characteristic two the Cartier operator suffices. This gives the $a$-number. The same implication, now applied to a different $w$ produced using divided Frobenius, gives the Newton polygon.

\section{Frobenius images and the conormal space}\label{sec:conormal}

We work in an \'etale chart of either full moduli stack. In the curve case set $A=\Jac C$, $d=g$ and use the whole first cohomology of $C$. In the double-cover case write $\iota$ for the involution and use the minus part of first cohomology throughout. The pullback and norm identities \cite[Sections 2--3]{mumford} split the Jacobian up to an isogeny of $2$-power degree into $\Jac B$ and $A$. Thus the minus part computes the invariants of $A$, integrally at $p$. Write $G=1$ in the first case and $G=\langle\iota\rangle$ in the second. We use a subscript $*$ for the whole space or the minus part, respectively.

The ambient parameter is smooth with tangent $H^1(C,T_C)^G$ and cotangent $H^0(C,\omega_C^2)^G$. For a double cover this can be seen directly. The choice of a square root of the branch line bundle is \'etale locally discrete, and one may order the branches. With $D$ their sum, invariant vector fields descend to $T_B(-D)$, as follows in a parameter $z^2=t$ at a branch point. Lifts of the local changes of trivialization of the pointed base give precisely these invariant fields. Thus the pointed deformation space is identified by pullback with $H^1(C,T_C)^G$. This includes the case of an \'etale cover. For the cotangent assertion use exactness of invariants and Serre duality.

\begin{lemma}\label{lem:upper}
Let $0\le f\le d$. On any smooth parameter with a rank-$d$ vector bundle $E$ and a map $\HHW:\ph^*E\to E$ for absolute Frobenius $\ph$, every component of the locus of stable rank at most $f$ has codimension at most $d-f$.
\end{lemma}

\begin{proof}
Trivialize and first consider arbitrary $d$ by $d$ matrices. Stable rank means the eventual rank of $\HHW^{[i]}=\HHW\circ\ph^*\HHW\circ\cdots\circ\ph^{(i-1)*}\HHW$. Put $n=d-f$. Over an algebraically closed field the condition is equivalent to the existence of a flag of subspaces $E_i$ of dimensions $0\le i\le n$, with $\HHW(\ph^*E_i)\subset E_{i-1}$ for $1\le i\le n$. Indeed the generalized zero space has dimension at least $n$ exactly in this case. On that space choose a line in the kernel and proceed on the quotient.

The incidence space is a vector bundle over the flag variety. The conditions have total codimension $\sum_{i=1}^n(d-i+1)$ at a fixed flag, and the flags have dimension $\sum_{i=1}^n(d-i)$. The projection is proper with a zero-dimensional geometric fibre supported at one point at the direct sum of one nilpotent shift of length $n$ and an invertible block of size $f$. At this matrix the flag is forced by the kernels of the iterates, in semilinear notation. Thus the image is irreducible of codimension $n$. Pull back along the matrix map by intersecting with its graph. The dimension inequality for intersection in a smooth ambient space gives the claim.
\end{proof}

Let $S$ be a smooth dense open of one reduced component of a stratum in the chart. Calculations at its generic point use $K=k(S)$ before passage to an algebraic closure $\Omega$. We may shrink $S$ for any of the finitely many rank conditions below. Put
\[
 V=H^1_{\DR}(C/S)_*,\qquad L=H^0(C,\omega_{C/S})_*,\qquad E=V/L.
\]
The notation denotes vector bundles on $S$. The cup product is perfect alternating on $V$ with $L$ Lagrangian. We use the linearized Frobenius and its adjoint
\begin{equation}\label{eq:fd}
 F:\ph^*V\longrightarrow V,\qquad D:V\longrightarrow\ph^*V .
\end{equation}
Both maps are horizontal for Gauss--Manin. The conjugate filtration for a curve and the Cartier isomorphism give
\begin{equation}\label{eq:fil}
 \ker F=\ph^* L=\im D,\qquad P_1=\im F=\ker D.
\end{equation}
Indeed $F$ is pullback by relative Frobenius, factoring through the injection $i:\ph^*E\hookrightarrow V$. Its image is isotropic by compatibility with the cup product and the degree $p$, hence Lagrangian. This proves the adjoint identities. If $q:V\to E$ is the quotient, $\HHW=qi$ is the Hasse--Witt map. The restriction $D|_L$ is its transpose by duality, the linearized Cartier operator. We use the usual Cartier operator on geometric fibres, in particular $\cC(b^p\alpha)=b\cC(\alpha)$ for rational functions $b$ and rational differentials $\alpha$.

Write $P_j=\im F^{[j]}$ and $r_j=\rank P_j$ for $j\ge1$. These are horizontal subbundles after shrinking. The ranks and the $a$-number are related by
\begin{align}
 r_j&=\rank\HHW^{[j-1]},\qquad r_1=d,\qquad r_{d+1}=f,\label{eq:ranks}\\
 r_j-r_{j+1}&=\dim(P_j\cap L),\qquad a(A)=\dim(P_1\cap L).\label{eq:drop}
\end{align}
Here $f$ denotes the actual generic $p$-rank. For \eqref{eq:ranks} use $F=i\ph^*q$ and the stable-rank characterization of $p$-rank. The latter and the Cartier description of the $a$-number are recalled in \cite[Lemma 4.10]{priesnotes}. They pass to the minus part by the prime-to-$p$ splitting, or by subtracting the invariants of $B$. For \eqref{eq:drop} use $P_{j+1}=F(\ph^*P_j)$ and \eqref{eq:fil}. These identities also explain why no inverse of Frobenius on $K$ is needed.

Let $N\subset H^0(C,\omega_C^2)^G$ be the conormal space of $S$ in the chart at its generic point. We will also use its base change to $\Omega$. The tangent space meant here is the fibre of the tangent bundle over $k$, tensored when necessary with $\Omega$. Passing first to a perfect closure and taking field derivations there would lose the tangent directions.

\begin{lemma}\label{lem:products}
For each horizontal subbundle $P\subset V$, after shrinking for constant ranks,
\begin{equation}\label{eq:products}
 (P\cap L)(P^\perp\cap L)\ \subset\ N.
\end{equation}
The product here is multiplication of differentials. More generally, if a section $w$ of $L$ has $\nabla w$ in $P\otimes\Omega^1_{S/k}$, then $w(P^\perp\cap L)\subset N$.
\end{lemma}

\begin{proof}
For $\xi$ in the tangent of $S$ and $w,w'$ regular differentials in $L$, the cup pairing of $\nabla_\xi w$ with $w'$ equals the evaluation of the Kodaira--Spencer class on $ww'$, up to sign. In local trivializations differences of lifts of $\xi$ give vector fields on overlaps. Contracting them with $w$ gives the cocycle for the derivative modulo the Hodge bundle. Serre pairing with $w'$ gives the assertion. The product is invariant in both cases. This proves the second statement, and the first follows by choosing $w$ in the intersection subbundle. In particular the calculation uses no division by two.
\end{proof}

\begin{proposition}\label{prop:conormal}
Every nonempty closed rank locus of $p$-rank at most $f$ is pure of codimension $n=d-f$ with generic rank $f$ on every component. Suppose $n>0$. Let $t$ be the last index with $r_t>f$. Then $P_t\cap L$ is a line. With a generator $v$ and $W=P_t^\perp\cap L$ one has
\begin{equation}\label{eq:conormal}
 \dim W=n,\qquad N=vW,\qquad Z Z\subset vW,\quad Z=P_1\cap L .
\end{equation}
\end{proposition}

\begin{proof}
First let $f'$ be the actual generic $p$-rank on a component of the closed locus, and take $t$ using $f'$ if $f'<d$. By \eqref{eq:drop} the intersection $P_t\cap L$ is nonzero. The dimension of $P_t^\perp\cap L$ is $d-r_t+\dim(P_t\cap L)=d-f'$. For $0\ne v\in P_t\cap L$, multiplication by $v$ is injective since the curve is integral. By Lemma~\ref{lem:products} the codimension is at least $d-f'$. The upper bound in Lemma~\ref{lem:upper} is $d-f$, so $f'=f$ and the two bounds agree. The case $f'=d$ is immediate.

We have proved $N=vW$. For any second $v'\in P_t\cap L$ the function $v'/v$ preserves $W$ by multiplication. A nonzero finite-dimensional space of rational differentials can be stable under multiplication by a rational function only if that function is constant, by its characteristic polynomial and geometric integrality. Thus the intersection is a line. Finally $P_1=P_1^\perp$ gives the last inclusion in \eqref{eq:conormal}. Notice that $Z\subset W$ because $P_t\subset P_1$.
\end{proof}

\section{The distinguished differential}\label{sec:zeros}

Throughout this section $f<d$. First work in odd characteristic. We examine the divisor of a generator $v$ of $P_t\cap L$ over $K$. In the double-cover case $v$ is anti-invariant.

\begin{lemma}\label{lem:principal}
Suppose that $v$ has a zero of order $s\ge2$ at $x$ on $C_\Omega$. Use a local coordinate $z$ vanishing at $x$ and write $v=a(z)\,dz$. If $x$ is fixed by the involution, take $z$ anti-invariant. For $1\le j<s$ with $p\nmid j$, requiring also that $j$ be odd at a fixed point, there is a tangent direction of $S$ over $\Omega$ for which the first variation of $v$ near $x$ is
\begin{equation}\label{eq:variation}
 d(z^j)
\end{equation}
up to rescaling of the section and change of first-order trivialization.
\end{lemma}

\begin{proof}
Consider the principal part of the vector field
\[
 \xi=\frac{z^j}{a(z)}\,\partial_z .
\]
At a pair of points exchanged by the involution take also the transported field at $\iota x$. At a fixed point $a$ is even, so $\xi$ is invariant for the allowed $j$. The class given by these principal parts in $H^1(T_C)^G$ annihilates $vW$ by the residue formula. Indeed contraction with $vw$ gives $z^j w$ at $x$, regular for every $w\in W$, and likewise at a second point. By \eqref{eq:conormal} this is a tangent of the reduced component $S$. It is nonzero. A vector field giving these principal parts globally would have poles of total degree less than $2g(C)-2$ and thus would vanish.

We calculate the full Gauss--Manin derivative in that direction. Take the complement of the chosen point or points and small neighbourhoods of them. The fields can be taken rational, regular on the overlaps, by using local \'etale coordinates. Glue the trivial first-order deformations by the infinitesimal change of coordinate with field $\xi$, using the corresponding change also at the second point. This gives the pullback of our family up to first-order isomorphism fixing the central fibre, by the tangent identification above. The form $v$ off the points and $v+\eps\,d(z^j)$ near $x$ glue to a relative differential, with the corresponding signed translate at a second point. This uses the Lie derivative of $v$, which is $d(\iota_\xi v)=d(z^j)$. At a fixed point an anti-invariant parameter is obtained by taking half the difference of a parameter and its translate.

For clarity, in the \v Cech--de Rham calculation of the derivative at the central fibre the two local derivatives and the overlap function are
\[
 \big(0,\ d(z^j)\ ;\ z^j\big),
\]
using near minus away for differences. They form the total coboundary of $(0,z^j)$. Indeed in the construction by the connecting map for absolute and relative differentials \cite{ko}, the base-direction term on the overlap is contraction of $v$ with the gluing field. One can perform the calculation on a smooth formal arc in $S_\Omega$ with the specified tangent, using product trivializations to first order. Our first-order relative form extends over the arc by local freeness and base change for the Hodge bundle. The contribution at a second point is another coboundary. Equivalently for two points one can use disjoint formal neighbourhoods, or refine the cover and take the differences of these same local functions on all overlaps. Thus the lifted form has zero covariant derivative at the central fibre.

The projection of this section into $V/P_t$ has zero value and derivative since $P_t$ is horizontal. Hence the projection vanishes over the dual numbers. Our form lies in the line $P_t\cap L$, as this intersection commutes with base change on the chosen open. Thus the actual pullback of $v$ agrees with the calculated lift up to multiplication by $1+c\eps$. This proves \eqref{eq:variation}.
\end{proof}

\begin{lemma}\label{lem:simple}
For $p>2$ the geometric zero divisor of $v$ is reduced.
\end{lemma}

\begin{proof}
A rescaling adds a scalar multiple of $v$ to the first variation. A change of local trivialization adds $d(h_0 a(z))$ for $h_0$ regular. The latter has order at least $s-1$, and at least $s$ if $p\mid s$.

In the double-cover case suppose first that a zero lies over a fixed point of the involution. Such a point is defined after a finite separable extension since the ramification divisor is \'etale over the parameter. Its order is even in an anti-invariant parameter. If positive, the order is at least two. A zero along this section has first variation with zero constant term, since we can choose coordinates keeping the section fixed. The case $j=1$ of Lemma~\ref{lem:principal} contradicts this. Making a finite separable extension of $K$ here does not restrict the available tangent directions.

Now suppose that $s\ge2$ at any remaining geometric point. The zero need not be separable over $K$. Choose a function $T$ over $K$ giving an \'etale coordinate at the underlying closed point of $C_K$. If $H$ is the monic irreducible polynomial of its residue, then $H(T)$ generates the maximal ideal there by \'etaleness. In this local ring write
\begin{equation}\label{eq:inseparable}
 v=U H(T)^m\,dT,\qquad H(T)=H_0(T^e),\qquad e=p^b
\end{equation}
with $U$ a unit and $H_0$ separable. Thus $s=em$. Write $z=T-\beta$ on the geometric fibre at $x$, with $\beta\in\Omega$.

A tangent vector of $S$ at our geometric generic point gives a map $K\to\Omega[\eps]/(\eps^2)$ lifting the inclusion, since nonzero denominators stay invertible. Pull back \eqref{eq:inseparable} by this map. Keep $\beta$ constant in the external field $\Omega$ and use the lifted \'etale coordinate. The first variation of the coefficient is
\begin{equation}\label{eq:jets}
 \dot U H^m+m U H^{m-1}\dot H .
\end{equation}
Here $\dot H$ varies the coefficients, and both $U$ and its first variation are regular in the local trivialization. We have made no extension of the derivation to an inseparable field.

If $m\ge2$, \eqref{eq:jets} has zero constant term. The allowed changes of trivialization preserve that assertion, contradicting Lemma~\ref{lem:principal} with $j=1$. Hence $m=1$ and $s=e$ is divisible by $p$. Modulo $z^s$, every variation in \eqref{eq:jets} is now a scalar multiple of the original unit $U$, since $T^e=\beta^e$ in this quotient. Both trivialization and scalar ambiguities vanish modulo $z^s$. But $s\ge p>2$ and $j=2$ gives $2z$ in this quotient, a nonzero element with zero constant term. This is impossible for a multiple of $U$.
\end{proof}

\begin{proposition}\label{prop:square}
In all the stated cases, on the geometric generic fibre one has
\begin{equation}\label{eq:square}
 w\in L,\quad w^2\in vW\quad\Longrightarrow\quad w\in\Omega v .
\end{equation}
In particular $Z=\Omega v$ and $a(A)=1$.
\end{proposition}

\begin{proof}
When $p>2$, regularity of $w^2/v$ implies by Lemma~\ref{lem:simple} that $w$ vanishes at every zero of $v$. Thus $w/v$ is regular and constant. Apply this to each element of $Z$ by \eqref{eq:conormal}.

When $p=2$ we are working with all differentials of the curve. For $u\in Z$ we have $u^2/v\in W\subset L$ and
\[
 \cC(u^2/v)=(u/v)\cC(v)=0 .
\]
It follows that $u^2/v\in Z$. The finite-dimensional space $\{u/v\mid u\in Z\}$ is stable under squaring, so contains only constants. Indeed a nonconstant function on this curve is transcendental over $\Omega$ and its successive squares are linearly independent. Now for $w$ as in \eqref{eq:square} the same Cartier identity gives $w^2/v\in Z=\Omega v$, as required.
\end{proof}

This proves the $a$-number assertions. Characteristic two for the full curve space required no deformation at zeros. In that characteristic the argument for a double cover would lack the projection onto the minus part and the invariant tangent description.

\section{The first positive slope}\label{sec:np}

The assertion for $f=d$ is immediate by ordinarity. Assume $n=d-f>0$. By Proposition~\ref{prop:square} each drop in \eqref{eq:drop} before stabilization is one. Hence $t=n=d-f$, $P_{n+1}$ has rank $f$ and $P_n\cap L$ is generated by $v$. Put $U=P_{n+1}$. Since $P_n=U+Kv$ at the generic point, $W=L\cap U^\perp$. The map $F:\ph^*U\to U$ is an isomorphism, and $U\cap L=0$.

\subsection{Removing the two ordinary parts}

We describe the integral setting for dividing a Frobenius iterate. Work on a smooth affine open of $S$ with \'etale coordinates. Lift it formally over $W(k)$ with these coordinates, writing $R$ for the $p$-adically complete coordinate ring. Take a lift $\sigma$ of Frobenius, with the chosen coordinates going to their $p$-th powers. The lifts exist by formal \'etaleness. Use the relative first crystalline cohomology on this lift, with its indicated projector. It is a finite locally free $R$-module $M$ with connection, perfect alternating pairing and horizontal operators
\begin{equation}\label{eq:integral}
 \Phi:\sigma^*M\to M,\qquad \Psi:M\to\sigma^*M,\qquad
 \Phi\Psi=p,\qquad\Psi\Phi=p .
\end{equation}
They are adjoint and $\Phi$ multiplies the pulled-back pairing by $p$.

We detail the comparison used here. Crystalline comparison with a smooth lift and derived base change are given in \cite[Theorem 7.1 and Corollaries 7.11 and 7.12]{bo}. The discussion after Corollary 7.11 identifies the connection on de Rham cohomology as Gauss--Manin. For the parallel description of horizontal operators and Hodge subbundles in Dieudonn\'e theory see \cite[Sections 2.3 and 2.5]{dejong}.

Over the affine open one can lift the curve successively modulo powers of $p$ by unobstructedness of smooth curves. Duality and the Hodge sequence give locally free cohomology with base change in degrees zero through two. Indeed the differential $H^1(\OO)\to H^1(\omega)$ is zero by the trace formula and vanishing of residues of exact differentials. Apply comparison at each level and pass to the limit. A section, available \'etale locally, gives a degree-one class generating $H^2$, and relative Frobenius pulls its twisted divisor back with multiplicity $p$. Thus Frobenius scales the cup pairing by $p$. Taking the adjoint yields \eqref{eq:integral}, using torsion freeness for the reverse composition. The integral pairing is alternating even for $p=2$ by graded commutativity and torsion freeness. Reduction gives \eqref{eq:fd}. The involution splits the data integrally when present, without having to lift it.

At a geometric point, lifting the coordinates to their Teichm\"uller values in the Witt vectors of the residue field gives by formal \'etaleness a lift commuting with Frobenius. Thus evaluation gives the integral crystalline module of the fibre. Abel pullback from its Jacobian is an isomorphism in degree one. To see this, lift the curve and take its relative Jacobian. In total degree one the Hodge terms for this abelian scheme are free by invariant differentials and the dual abelian scheme. All possible outgoing differentials vanish in characteristic zero and have torsion-free targets, by translation invariance of the cotangent bundle and freeness of $H^1(\OO)$, since invariant forms are closed. Thus the degree-one Hodge sequence holds integrally. Abel pullback is an isomorphism on both pieces modulo $p$ by Jacobian duality, and one uses Nakayama. The map is independent of the base point, since translations act trivially on $H^1$ by K\"unneth. Thus it respects the involution, so the minus part computes the Prym slopes by the norm and pullback splitting.

\begin{lemma}\label{lem:unit}
There is a horizontal submodule $\widetilde U\subset M$ lifting $U$ on which the linearized Frobenius is invertible. It is isotropic and locally a direct summand as an $R$-module. The quotient $M_0=\widetilde U^\perp/\widetilde U$ inherits \eqref{eq:integral} with its connection and pairing. Its geometric slopes are those of $M$ with the $f$ zeros and $f$ ones deleted.
\end{lemma}

\begin{proof}
This is the unit-root case of \cite[Theorem 2.4.2]{katz}. For $f=0$ take zero. For $f>0$ the break $(f,0)$ is on the Hodge polygon since $\Phi$ has rank $d$ modulo $p$. We include the construction. Locally lift $U$ to any module summand and iterate $Q\mapsto\Phi(\sigma^*Q)$ on summands lifting $U$. Projection to the chosen lift along a fixed complement is invertible on the image, since it is so modulo $p$. With $b=n+1$, the $b$-th iterate is a strict contraction on the graphs of these summands. Indeed in the matrix of $\Phi^{[b]}$ the lower blocks are divisible by $p$, and the upper left block is invertible. On a graph $X\equiv0\bmod p$ the new graph is
\[
 (C_0+D_0\sigma^b X)(A_0+B_0\sigma^b X)^{-1}
\]
in block notation. If two inputs agree modulo $p^j$ for $j\ge1$ the outputs agree modulo $p^{j+1}$. Completeness gives a unique fixed graph, also fixed by the one-step operation. On the quotient by that graph the $b$-fold map is zero modulo $p$. Thus modulo $p^j$ the image of $\Phi^{[bj]}$ is exactly the reduction of $\widetilde U$. Those images are stable under the connection, proving horizontality.

Iteration of the pairing identity gives isotropy. The two operators preserve the summand and its orthogonal in their respective pullbacks, by adjunction and invertibility on the summand. Frobenius on the quotient by the orthogonal is $p$ times the dual inverse of an invertible map. This gives the assertion about slopes.
\end{proof}

Write $V_0=U^\perp/U$, the reduction of $M_0$. Its Lagrangian Hodge space $L_0$ identifies with $W=L\cap U^\perp$. Denote the reduced operators there by $F_0,D_0$ and put $Q_j=\im F_0^{[j]}$. Since $U^\perp+L=V$, Frobenius on $\ph^*U^\perp$ has image $P_1$. It follows that
\begin{equation}\label{eq:local}
 Q_j=P_j/U,\qquad
 \dim Q_j=n+1-j\quad(1\le j\le n+1),\qquad Q_n=K v .
\end{equation}
Here and below we also write $v$ for its image in $L_0$. The kernel of $F_0$ is $\ph^* L_0$, by containment and dimension. In particular \eqref{eq:fil} holds on this quotient with $P_1$ replaced by $Q_1$. The connection on $V_0$ is the induced one. For sections of $L_0$ it computes the original derivative pairing on their unique representatives in $W$, because $U$ and $U^\perp$ are horizontal and the pairing descends.

\subsection{A divided iterate}

The cases $n=1,2$ of \eqref{eq:polygon} follow immediately by symmetry and denominators. Assume $n\ge3$. Select a section $x$ of $V_0$ so that $F_0^{[n]}(1\otimes x)$ is nonzero generically. One member of a local basis suffices. Use this image as the generator $v$.

\begin{lemma}\label{lem:coefficient}
On $M_0$ put
\begin{equation}\label{eq:divided}
 B=p^{-1}\Phi_0^{[n+1]},\qquad
 u=\overline B(1\otimes x),
\end{equation}
where the subscript on $\Phi_0$ indicates the integral operator on $M_0$ and the bar means reduction. Then $B$ is integral and horizontal, and $u$ is a horizontal section of $V_0$. At the generic point,
\begin{equation}\label{eq:nonzero}
 0\ne F_0^{[n-1]}(1\otimes u)\in K v .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:local}, $\Phi_0^{[n+1]}$ is zero modulo $p$ on the reduced open under consideration. Division is integral there. The horizontality identity can be divided by $p$ since the modules and the completed relative differentials of the smooth lift are $p$-torsion free. The input $1\otimes x$ is horizontal for the Frobenius pullback connection in characteristic $p$, so $\nabla u=0$. Cancelling $p$ in the composition with $\Psi_0$ gives
\[
 D_0u=1\otimes v .
\]
The map $D_0|_{L_0}$ is the transpose of the Hasse--Witt operator on $V_0/L_0$, nilpotent with a single string of length $n$. Indeed the rank of the $j$-fold iterate of the restriction, using the successive twists in adjoint order, is $\dim Q_{j+1}=n-j$ for $0\le j\le n$ by \eqref{eq:local}. Thus there exists $w\in L_0$ satisfying
\begin{equation}\label{eq:pre}
 D_0 w=1\otimes v .
\end{equation}
Indeed its image has dimension $n-1$ and equals the kernel of the next $n-1$ steps on $\ph^* L_0$. This kernel contains $1\otimes v$ since $D_0v=0$. This argument works over $K$ with linearized maps.

We have $u-w\in Q_1$ and $w\in Q_2^\perp$, the latter since the two-step adjoint kills $w$. Frobenius kills $L_0$ in the pulled-back domain. Thus the image in \eqref{eq:nonzero} belongs to $Q_n$. If it were zero we would have $u-w\in Q_2$. In fact on the pullback of $Q_1$ the kernel of $F_0^{[n-1]}$ is precisely the pullback of $Q_2$ by inclusion and ranks. Membership descends by faithful flatness.

In that case horizontality of $u$ and $Q_2$ gives $\nabla w\in Q_2\otimes\Omega^1_{S/k}$ at the generic point, so $\langle\nabla w,w\rangle=0$. Using the representative of $w$ in $W$, the derivative pairing discussed after \eqref{eq:local} gives $w^2\in N=vW$. By Proposition~\ref{prop:square} this forces $w$ to be proportional to $v$, contradicting \eqref{eq:pre}.
\end{proof}

\subsection{The slope calculation}

Work now on the geometric generic fibre. Use semilinear notation, write $\Lambda$ for the lattice of $M_0$ over $\mathcal W=W(\Omega)$ and $\Phi$ for its Frobenius. Lift $x$ to $\widetilde x$ and set
\[
 y=\Phi^n\widetilde x,\qquad z=\Phi^{n-1}\widetilde x,\qquad T=\Phi^n/p .
\]
By \eqref{eq:divided} and \eqref{eq:nonzero}, $\Phi^{n+1}\widetilde x/p$ reduces to $u$ and $Ty$ reduces to a nonzero multiple of $v$ modulo $p\Lambda$. Consider the two lattices
\begin{equation}\label{eq:lattices}
 \Lambda'=\mathcal W y+p\Lambda,\qquad
 \Lambda''=\mathcal W z+\Lambda'.
\end{equation}
The operator $T$ preserves $\Lambda'$ since $T(p\Lambda)=\Phi^n\Lambda\subset\Lambda'$ and $Ty\in\Lambda'$. Furthermore
\[
 Tz=\Phi^{n-2}\big(\Phi^{n+1}\widetilde x/p\big).
\]
Its reduction modulo $p\Lambda$ belongs to $Q_{n-1}$, since $u\in L_0+Q_1$ and $n-2\ge1$. It does not belong to $Q_n$, since applying $F_0$ to that reduction gives the nonzero vector in \eqref{eq:nonzero}, whereas $F_0$ kills $Q_n$. The vectors $\bar z,\bar y$ form a basis of $Q_{n-1}$ by the same test. Thus $T$ preserves $\Lambda''$ and acts bijectively on the line $\Lambda''/\Lambda'$. All tests of representatives here are modulo $p\Lambda$.

Since $p\Lambda''\subset\Lambda'$, the reduction of $T$ on $\Lambda''/p\Lambda''$ cannot be nilpotent. An integral Frobenius with nonnilpotent reduction has least slope zero \cite[Section 1.3, (1.3.3)]{katz}. It follows that the least slope on $M_0$ is $1/n$. Its multiplicity is divisible by $n$, and the complementary slope is distinct with equal multiplicity. This accounts for the entire height $2n$. Lemma~\ref{lem:unit} gives \eqref{eq:polygon}. This completes the proof of Theorem~\ref{thm:curves} and of the generic claims of Theorem~\ref{thm:prym}.

\section{Existence for Pryms}\label{sec:exist}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:prym}]
For $h=0$ use \cite[Theorem 2.3]{gp}. We give concrete starting covers for $h\ge1$ and $r=0,1$. For $r=0$ this is the even-partition construction of \cite[pp.~346--347]{mumford} and \cite[Section 5]{fvdg}.

Choose a hyperelliptic double cover $Y\to\PP^1$ of genus $d=h-1+r$ with $p$-rank $f$, again using \cite[Theorem 2.3]{gp}, or an elliptic curve in dimension one. Let $S_1$ be its branch set. Take a second double cover with two branch points $S_2$, with $|S_1\cap S_2|=r$. The normalization $C$ of the fibre product is connected with group $(\Z/2)^2$, since the two branch sets are different. The third quadratic quotient $B$ has branch set $S_1\mathbin{\triangle}S_2$ of size $2h+2$. Among the points on the line only those in $S_1\cap S_2$ have inertia in the subgroup for $C\to B$. Each yields two branch points on $B$. The minus cohomology for $C\to B$ is the sum of the first cohomologies of the two original quotients, by the three character projectors. The second is rational, so the desired $p$-rank is $f$.

Let $h\ge1$ and $r\ge2$. Write $f=f_1+f_2$ with $0\le f_1\le d-1$ and $0\le f_2\le1$. By induction choose a cover in $\R_{h,2r-2}$ of Prym $p$-rank $f_1$. Attach to its source at a ramification point an elliptic curve of $p$-rank $f_2$ at the origin, with involution $[-1]$ on that curve. The resulting stable curve with involution has compact type. The rank on its minus part is $f$ by normalization.

Here are details of the smoothing argument. Work in the local moduli of stable curves equipped with this involution. It is smooth at this point and the persistence of the node defines a smooth divisor. Indeed the deformation space of the stable curve is smooth with one node parameter, independent of the deformations of the pointed components \cite[Proposition 1.5]{dm}. The involution acts on the tensor product of the two tangent lines of the branches by $(-1)(-1)=1$. Its fixed deformation space is smooth and retains the node parameter. To see this on the completed versal ring, lift an eigenbasis of cotangent vectors by averaging, using the average of a generator of the node ideal for the invariant smoothing coordinate. These are regular parameters, and the fixed locus is given by setting the negative coordinates to zero. Stability rules out infinitesimal automorphisms, so the action on a fixed deformation lifts uniquely with the given specialization. This calculation applies in the algebraic stack of stable curves with involution, obtained by specifying the automorphism in the inertia stack. On the divisor the two pointed equivariant deformations are independent. Marking a chosen ramification point costs no dimension, since these choices form a finite \'etale set.

Shrink so that all fibres are of compact type and there is at most this one node. Use the minus part of $H^1(\OO)$ and its Frobenius in Lemma~\ref{lem:upper}. Every component of the locus of rank at most $f$ through the point has codimension at most $d-f$. On the divisor the ranks are additive. By Proposition~\ref{prop:conormal} on the first factor and the ordinary and supersingular loci on the elliptic factor, the codimension \emph{in the divisor} is at least
\[
 (d-1-f_1')+(1-f_2')\ \ge\ d-f
\]
for each pair with $f_1'+f_2'\le f$. Thus such a component through the point cannot be contained in the divisor. The smooth fibres off the divisor have quotient genus $h$ by constancy of the invariant rank of $H^1(\OO)$. Riemann--Hurwitz gives $2r$ branch points. The exact-rank-$f$ condition is open inside the closed rank locus and holds at the starting point. This proves existence and completes the proof.
\end{proof}

\section{Ordinarity of the other factor}\label{sec:other}

\begin{proof}[Proof of Theorem~\ref{thm:other}]
Since $p>2$, invariant and anti-invariant differentials on the same covering curve have invariant squares. On a smooth dense open of the chosen reduced stratum, if either factor is generically nonordinary it has a nonzero regular differential $u$ in the kernel of Cartier. We can work with such a section locally after shrinking for constant ranks, by \eqref{eq:fil}. In its own summand $u$ lies in the intersection of the Hodge bundle and the Lagrangian image of Frobenius. The proof of Lemma~\ref{lem:products} works in either summand since its pairing is perfect, the image is horizontal and the product is invariant. Thus
\begin{equation}\label{eq:other}
 u^2\in N\subset H^0(C,\omega_C^2)^G
\end{equation}
for the conormal of our chosen stratum, regardless of which rank defined it.

Suppose first that we fixed the rank of the Prym. If its prescribed rank is full then $N=0$ at the generic point. Otherwise $N=vW$ with $v$ anti-invariant and having only simple zeros by Lemma~\ref{lem:simple}. If the base were nonordinary, take $u$ invariant in \eqref{eq:other}. Then $u^2/v$ is regular on $C$, so $u/v$ is regular and constant. This is impossible since $u$ and $v$ have opposite signs.

Suppose instead that we fixed the rank of the base. The parameter maps smoothly to the base moduli, with the free choices of distinct branch points and \'etale choices of roots. For a pointed elliptic base one marks the first branch and takes it as origin. Thus each component lies generically over a component of the corresponding base stratum, with generic branch points. In genus at least two the conormal is the pullback of the base conormal. Under the invariant cotangent identification this is the pullback of quadratic differentials, up to the scalar $2$ from trace. This follows by pairing with the invariant vector fields descending to $T_B(-D)$ and then forgetting the marks. For a nonordinary base its distinguished differential pulls back to an invariant $v$ with simple zeros. Indeed the branch points avoid its zeros by genericity, and a regular nonvanishing differential acquires order one at tame simple ramification. For an elliptic base of rank zero the same assertion holds using its nowhere vanishing differential and the full one-dimensional cotangent at the supersingular point. Thus all elements of $N$ are multiples of this $v$ by regular forms on $C$. Taking $u$ anti-invariant in \eqref{eq:other} again gives a contradiction. For an ordinary base, including genus zero, use $N=0$.
\end{proof}

\begin{corollary}\label{cor:many}
Assume $p>2$. Take a smooth positive-genus base with distinct ordered marks varying freely in the full pointed moduli space. Choose finitely many connected double covers, prescribing for each an even subset of the marks as its branch set, possibly empty. Require the covers to be pairwise nonisomorphic over the geometric base. Among the base and the Pryms, prescribe the $p$-rank of a single factor. On every resulting component all the other factors are generically ordinary.
\end{corollary}

\begin{proof}
In genus one add a free origin if necessary. A Prym of dimension zero is ordinary and imposes no restriction. The maps forgetting extra marks and cover choices are smooth, since the latter choices are \'etale locally discrete. In particular all assertions comparing the base with a Prym follow from Theorem~\ref{thm:other}, and all factors are generically ordinary on the unconstrained space.

Suppose the first Prym has prescribed nonordinary rank and a second Prym is generically nonordinary. Denote their covers by $\pi_i:C_i\to B$, with branches $D_i$, and write $D$ for the sum of all marks. The cotangent space for either cover maps into the common cotangent by
\[
 H^0(B,\omega_B^2(D_i))\ \subset\ H^0(B,\omega_B^2(D)).
\]
Here invariant quadratic differentials on $C_i$ come from the left side by pullback, up to an invertible scalar in the duality, by the local formula $t=z^2$ and trace. The conormal of the prescribed rank is the image of $v_1 W_1$ for the first cover. A nonzero anti-invariant Cartier kernel form $u_2$ for the second contributes $u_2^2$ to the same conormal by the derivative pairing. Thus on the normalization of their geometric compositum, with projections $q_i$, one has
\[
 (q_2^*u_2)^2=q_1^*v_1\,q_1^*w_1,\qquad w_1\in W_1 ,
\]
absorbing any scalar into $w_1$.

The compositum has group $(\Z/2)^2$. Its inertia at any branch is cyclic of order two, so $q_1$ ramifies only over $D_2\setminus D_1$. These extra marks are generic over the constrained first cover. They avoid the images of the zeros of $v_1$. Thus $q_1^*v_1$ still has simple zeros. Proportionality of the two pulled-back forms would follow, contradicting their distinct characters.
\end{proof}

\section{Transversality at a point of \texorpdfstring{$a$}{a}-number one}\label{sec:trans}

The conormal calculation has the following pointwise version. It also records which deformation directions remain available near the boundary.

\begin{proposition}\label{prop:trans}
At every smooth curve or double cover in the stated moduli problems where $A$ has $p$-rank $f<d$ and $a$-number one, the $p$-rank stratum is smooth of codimension $n=d-f$. The map to polarized abelian varieties is transverse to the corresponding $p$-rank stratum there.
\end{proposition}

\begin{proof}
Use the Hasse--Witt bundle $E$ on the ambient chart. At the point in question the stable image of $\HHW$ has dimension $f$. It extends \'etale locally to a rank-$f$ subbundle $E'$ with $\HHW:\ph^*E'\simeq E'$. In fact on the open Grassmann bundle where this image has full rank, the operation $J\mapsto\HHW(\ph^*J)$ has zero differential in the fibre directions. Its fixed point equation thus has invertible relative Jacobian.

On $E/E'$ the operator at the point is one nilpotent string of length $n$. Choose a section $e$ which with its first $n-1$ iterates gives a basis there, hence on a neighbourhood. The condition of $p$-rank $f$ is now the vanishing of the $n$ coordinates of
\begin{equation}\label{eq:equations}
 \overline{\HHW}^{[n]}(1\otimes e)\quad\text{in }E/E',
\end{equation}
where $\overline{\HHW}$ denotes the quotient operator. Indeed these equations give nilpotence, and a nilpotent operator in dimension $n$ satisfies them.

In $V$ the subbundle $U'=i(\ph^*E')$ is horizontal and projects isomorphically onto $E'$. Lift $e$ locally to $x$ in $V$. The section $F^{[n]}(1\otimes x)$ is horizontal and represents \eqref{eq:equations} on passage to $V/(L+U')$. At the point subtract its $U'$-part, using any section of $U'$ with that value. The remaining value $v$ belongs to $L$ and is nonzero. Indeed the $(n-1)$-st iterate of $e$ is nonzero in $E/E'$, and $i$ is injective. The differential of \eqref{eq:equations} is, up to sign, the derivative of the Hodge subbundle evaluated at $v$ modulo $E'$. This follows by subtracting also a section of $L$ of value $v$ and taking the derivative of the resulting section of value zero. Pairing with $W=L\cap(U')^\perp$ identifies the transpose with multiplication $w\mapsto vw$. This is injective, so all $n$ equations are independent to first order.

Since the equations cut out the locus set-theoretically, their independence proves smoothness for the reduced stratum. For transversality use the smooth stack of abelian varieties with the indicated polarization. Smoothness for degree prime to $p$ follows on adding sufficiently high prime-to-$p$ level by Mumford's theorem, as stated in \cite[Theorem 2.3.1]{lovering}. For Pryms the restriction of the Jacobian polarization has kernel contained in the intersection with the complementary invariant abelian subvariety, hence killed by two.

Abel pullback identifies the Hasse--Witt bundles of a Jacobian and its curve. For a Prym, restriction from the Jacobian identifies the minus part with the Prym bundle by the prime-to-$p$ isogeny. Both identifications commute with Frobenius and base change. Thus we may choose the stable-image branch and generator on the abelian moduli first and pull them back. Independence of the equations already on the source gives independence on the target and transversality.
\end{proof}

\begin{corollary}\label{cor:nodal}
In the moduli stack of stable curves, consider a nodal curve with exactly one nonordinary normalization component, of $a$-number one. The stratum of its $p$-rank is smooth there and transverse to the stratum with its given dual graph.
\end{corollary}

\begin{proof}
Use Frobenius on $H^1(\OO)$ to define the rank, counting the first Betti number of the graph. The normalization sequence expresses this module as an extension of the sum for the normalized components by graph cohomology, with bijective Frobenius on the latter. On the stratum of fixed graph the quotient by the stable part therefore has the single nilpotent string of the nonordinary component at the point. Construct the equations \eqref{eq:equations} in the smooth ambient stack. Along the graph stratum one can take $E'$ to be the inverse image of the sum of the ordinary factors and the continuing invertible part on the nonordinary component, by the \'etale uniqueness at the selected point. Thus their differentials are already independent when varying that pointed component alone, by Proposition~\ref{prop:trans}. In genus one the identical argument for a pointed elliptic curve uses its one-dimensional space of regular differentials. The node parameters remain independent.
\end{proof}

\section{Two applications}\label{sec:additional}

\subsection{Double covers of a hyperelliptic curve}

\begin{corollary}\label{cor:hypprym}
Let $p>2$ and $g\ge2$. On every component of the hyperelliptic locus of any given $p$-rank, every connected \'etale double cover of the geometric generic curve has ordinary Prym.
\end{corollary}

This gives the degree-two case of the question in \cite[Section 9.2]{op}, including also rank zero.

\begin{proof}
Write $X\to\PP^1$ for the generic hyperelliptic curve and order its branch set $D$. Ordering the branch points is an \'etale choice. By the even-partition construction \cite[pp.~346--347]{mumford}, \cite[Section 5]{fvdg}, such covers come from partitions of $D$ into two nonempty even subsets. Indeed either subset gives a quadratic cover of the line. Their compositum is unramified over $X$ and its Prym is isogenous to the product of the two Jacobians by the character splitting. The two other quadratic subfields recover the partition, and there are $2^{2g}-1$ unordered partitions, as many as nonzero two-torsion points.

Let $Y$ be either quadratic cover of the line, of positive genus. On the configuration of all marks modulo projectivities, if $Y$ were generically nonordinary on our component, its Cartier kernel would supply a nonzero $u$ with $u^2$ in the conormal, just as in \eqref{eq:other}. Indeed its branch subset $D_Y$ has at least four points. Forgetting the other marks is smooth, and as in the proof of Corollary~\ref{cor:many} the square descends up to an invertible scalar to
\[
 H^0(\PP^1,\omega_{\PP^1}^2(D_Y))\subset H^0(\PP^1,\omega_{\PP^1}^2(D)).
\]
The derivative pairing works also for genus one. A ramification point gives an origin, and the involution acts by minus one on the translation vector fields, so there is no invariant infinitesimal automorphism. For ordinary $X$ the conormal vanishes. Otherwise on the compositum the square of the pullback of $u$ is divisible by the pullback of the distinguished form of $X$. The latter still has simple zeros, since the map to $X$ is \'etale. Proportionality would contradict the distinct characters. Genus-zero quotients contribute nothing.
\end{proof}

\subsection{Adding one or two supersingular elliptic polygons}

Write $\sigma=(1/2,1/2)$ and let $\oplus$ mean the ordered union of slope lists. The following application uses the intersection argument of Pries \cite[Propositions 3.1 and 3.3]{priescases}. Her Proposition 3.3 gives the case $f=0$, $j=1$ once the lower-genus polygon is known. See also her Corollary 4.1 for examples and Theorem 4.3(2) for existence when $b=3$, $j=1$ and $f$ is arbitrary. The difficulty for $j=2$ is illustrated in \cite[Example 4.6(3)]{priescases}. Ray \cite[Lemma 6.1]{ray} proves existence for $b=3$, $f=0$, $j=2$. Our estimate below rules out intersection components supported entirely on products.

\begin{corollary}\label{cor:next}
In every characteristic $p>0$, let $b\ge3$, $f\ge0$ and $j\in\{1,2\}$. Set $g=b+f+j$. There is a smooth curve of genus $g$ with Newton polygon
\[
 \xi=\nu_{b+f,f}\oplus\sigma^{\oplus j}.
\]
For $j=1$ the locus in $\M_g$ is pure of codimension $g-f+1$.
\end{corollary}

\begin{proof}
Use the irreducible closed Torelli locus in $\A_g$, the image of compact-type curves, of dimension $3g-3$. The Jacobian of such a curve is the product of the Jacobians of its positive-genus components. See \cite[Sections 2.2--2.4]{priescases} and \cite[Section 5.3.1]{priesnotes}. The stratum of $\xi$ meets this locus by Theorem~\ref{thm:curves} in genus $b+f$, adjoining $j$ supersingular elliptic tails. Since $1/b<1/2$, the stratum in $\A_g$ is irreducible by \cite[Theorem A]{chai}, forgetting prime-to-$p$ level. It has codimension $b+2j=g-f+j$ by Oort's dimension formula \cite{oortdim}, as stated in \cite[Theorem 6.10]{priesnotes}. Indeed the sum of the ceilings of the ordinates at integers $1,\ldots,g$ has $f$ zeros, $b$ ones and $j$ twos. Every intersection component thus has dimension at least
\[
 2g-3+f-j
\]
by the dimension inequality in the smooth ambient stack. All dimension inequalities here can be computed on compatible \'etale charts.

A nonsmooth curve of compact type has at least two positive-genus components by stability. The slope $1/b$ and its complement belong to a single component by the denominator condition. Suppose there are $s\ge1$ components of genus at least two and $t$ elliptic components. The dimension of their Jacobian products is at most
\[
 2g-3s-2t+f
\]
by the $p$-rank dimensions in each genus, counting an elliptic factor of rank $e$ in dimension $e$. The attaching points contribute no parameters to the product. This bound is strictly below the required dimension except possibly for $s=t=1$ and $j=2$. In that case even after removing the elliptic factor the large component has slope $1/b$ and at least one pair of half slopes. If the elliptic rank is $e$, the large component has genus minus rank $b+1+e$, so its least positive slope $1/b$ strictly exceeds the minimum $1/(b+1+e)$. By Theorem~\ref{thm:curves} it loses at least one more dimension. There are only finitely many partitions to consider, so smooth curves occur.

For $j=1$ the nonminimal polygon loses at least one dimension on every rank component of $\M_g$ by the same theorem. Conversely each component of its inverse image has codimension at most $g-f+1$ by the graph intersection inequality for the morphism to $\A_g$. This proves purity.
\end{proof}

\section{Why genericity matters}\label{sec:examples}

The nonvanishing in Lemma~\ref{lem:coefficient} uses an identity on a family if \eqref{eq:nonzero} fails generically. Vanishing at a single point gives no such identity to differentiate. Here are three smooth examples with the same $p$-torsion over the algebraic closure and different Newton polygons.

Over $\F_3$ take the smooth projective models of $y^2=H(x)$, with $H=\sum_{i=0}^9 b_i x^i$ squarefree. The entries in the first column give $b_0,\ldots,b_9$ in that order. Write $N_j$ for the number of points over $\F_{3^j}$ and $P$ for the zeta numerator.

\begin{center}
\small
\begin{tabular}{@{}lclc@{}}
\toprule
Coefficients & $(N_1,N_2,N_3,N_4)$ & $P(T)\bmod T^5$ & Least slope\\
\midrule
\texttt{0101121211} & $(4,10,28,106)$ & $1+6T^4$ & $1/4$\\
\texttt{0202120121} & $(4,16,46,64)$ & $1+3T^2+6T^3$ & $1/3$\\
\texttt{0210001211} & $(4,10,28,82)$ & $1$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}

The Cartier matrix $(b_{3i-j})_{1\le i,j\le4}$, with missing coefficients zero, has rank three and fourth power zero in all three cases. This formula follows by writing $x^{j-1}dx/y=x^{j-1}H(x)\,dx/y^3$ and extracting Cartier terms. Hence $f=0$ and $a=1$. The first two Cartier kernels are generated by $(1+x^2+2x^3)\,dx/y$ and $(1+2x^2+2x^3)\,dx/y$ respectively. Both differentials have simple zeros. The table can be checked by adding one point at infinity to the affine counts and using
\[
 P(T)=\exp\left(\sum_{j\ge1}(N_j-1-3^j)T^j/j\right).
\]
The remaining coefficients follow by the functional equation. The lower convex hull of the coefficient valuations gives the slopes \cite[Theorem 4.4, Lemma 4.5 and Notation 4.6]{priesnotes}.

For an example of Theorem~\ref{thm:other}, take the first $H$ and the auxiliary rational double cover given by $y_2^2=1+x^2$. The product $H(x)(1+x^2)$ is squarefree, and the corresponding genus-five curve has Cartier determinant $1$ in $\F_3$. The construction of Section~\ref{sec:exist} gives an \'etale double cover of this ordinary curve whose Prym has the first polygon in the table.

The accompanying scripts check the table by finite-field counts and independently recover the numerators from Euler factors at monic irreducibles of degrees at most four. The proofs of the theorems use no finite search.

\paragraph{Status and checks.}
The text was primarily generated with OpenAI Codex. The proof received separate automated reviews. No human verification is claimed.

\end{document}